\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\T}{\mathcal T}
\newcommand{\ord}{\operatorname{ord}}
\title{Raynaud theta divisors and Newton polygons in unramified abelian towers}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study the characterwise Newton polygons in an unramified
\(\Z_p^d\)-tower of curves over an algebraically closed field of
characteristic \(p\). The central height, truncated at \(1/2\), is an
exact rescaling of the order of the Raynaud theta divisor along the
corresponding formal one-parameter direction. The dimensions of the
formal subtori lying in the divisor determine an exceptionality
threshold for the moments of this height. Independently of the
nonvanishing of the restricted theta equation, the number of distinct
characterwise polygons is eventually polynomial in the layer index.
In characteristic two and genus three with p-rank two, ordinary elliptic double-cover directions give an exact mean-height formula.
\end{abstract}

\section{Statement}
Let \(X/k\) be a smooth projective geometrically connected curve over an
algebraically closed field of characteristic \(p\), of genus \(g\) and
\(p\)-rank \(f\). Suppose \(t=g-f>0\), and fix a connected unramified
\(\Gamma\simeq\Z_p^d\)-tower with \(1\le d\le f\).
Write \(X_n\) for the layer with deck group \(G_n=\Gamma/p^n\Gamma\).
A primitive character at level \(n\) is one of exact order \(p^n\).
Let \(s_1(\chi)\le\cdots\le s_{2t}(\chi)\) be the local-local
Newton slopes of its character summand, \(P_\chi(j)=\sum_{i\le j}s_i\),
and \(H(\chi)=P_\chi(t)\). Put \(e_n=(p-1)p^{n-1}\).
The compatible Cartier duals of the \(G_n\) give a formal torus
\(\T\subset\widehat{\operatorname{Pic}^0 X}\); its construction is
recalled below. Let \(\theta\in k[[\Gamma]]\) be the restriction to
\(\T\) of a local equation for Raynaud's theta divisor \(\Theta_B\),
where \(B=F_{X*}\mathcal O_X/\mathcal O_X\).
For an integral primitive direction \(a=(a_i)\in\Z_p^d\) set
\[
 L(a)=\ord_Z \theta\big((1+Z)^{a_1}-1,\ldots,(1+Z)^{a_d}-1\big),
 \qquad \ord_Z 0=\infty .
\]
Probability at level \(n\) is uniform over primitive characters.

\begin{theorem}[Theta formula]\label{thm:theta}
If \(\chi_i=\zeta_{p^n}^{a_i}\), then
\[
 \min\{H(\chi),1/2\}=\min\{L(a)/e_n,1/2\}.
 \tag{1}
\]
The formula holds for every primitive lift \(a\). If \(t=1\),
the left-hand side is \(H(\chi)\).
\end{theorem}

\begin{theorem}[Moment threshold]\label{thm:mom}
Assume \(\theta\ne0\), let \(b\) be the greatest dimension of a formal
subtorus of \(\T\) contained in \(\Theta_B\), and put \(r=d-b\).
Use \(b=0\) if only the identity subtorus is available.
There are finitely many subtori of maximal dimension.
If \(b=0\), then \(H=O(p^{-n})\) uniformly and
\(\mathbb E H^q=C_qp^{-qn}\) eventually, for each positive integer \(q\).
If \(b>0\), then for every positive integer \(q\),
\[
 \mathbb E H^q\sim
 \begin{cases}
 C_qp^{-qn},&q<r,\\
 C_q n p^{-rn},&q=r,\\
 C_qp^{-rn},&q>r.
 \end{cases}
 \tag{2}
\]
All \(C_q\) here are positive rationals.
The distribution of \(e_nH\) converges in total variation to that
of \(L\) on Haar-uniform primitive directions, with error \(O(p^{-rn})\).
If \(b>0\), the maximum height does not tend to zero.
If \(\operatorname{Pic}^0X\) is simple then \(b=0\); if \(d=f\),
\(b\) is the maximum \(p\)-rank of an abelian subvariety of
\(\operatorname{Pic}^0X\) contained in \(\Theta_B\).
\end{theorem}

\begin{theorem}[Counting polygons]\label{thm:count}
Without a hypothesis on \(\theta\), the number of distinct \(P_\chi\),
and the number of distinct individual slopes, are each eventually
rational polynomials in \(n\) of degree at most \(d-1\).
For every \(Q\in\mathbb Q[s_1,\ldots,s_{2t}]\), eventually
\[
 \mathbb E Q(s_1,\ldots,s_{2t})
 =\sum_{j=0}^{d-1+\deg Q} A_j(n)p^{-jn},
 \qquad A_j\in\mathbb Q[n],\quad\deg A_j\le d-1.
 \tag{3}
\]
\end{theorem}

\section{Frobenius and the theta equation}
Write \(W=W(k)\), \(\Lambda=W[[\Gamma]]\), \(R=k[[\Gamma]]\),
and extend Witt Frobenius \(\sigma\) by fixing the group elements.
The local-local Iwasawa--Dieudonn\'e module \(M\) is free of rank \(2t\)
over \(\Lambda\), with exact control
\(W[G_n]\otimes_\Lambda M=M_n\) at every level, compatibly with
\(F,V\), by Cais \cite[Theorem B(i)]{cais}.
The mod-\(p\) comparison identifies the Hodge pieces of \(M_n/p\) with
the Cartier-nilpotent differentials and the Frobenius-nilpotent part
of \(H^1(X_n,\mathcal O)\); both have dimension \(t|G_n|\)
by Riemann--Hurwitz and Deuring--Shafarevich.
The Frobenius kernel is the first of these pieces. One can choose at
the base \(t\) preimages whose images form a basis of the mod-\(p\)
Frobenius image. Lift them to \(M/p\).
Their images have a unit \(t\)-minor at the base and hence in \(R\).
At every finite quotient the span is free of rank \(t\) and,
by the dimension just stated, is the entire image. Subtract the
corresponding columns from the other columns, applying \(\sigma^{-1}\)
to the subtraction coefficients. The error vanishes in every finite
quotient, hence vanishes upstairs. We obtain a basis with
\[
 F=\begin{pmatrix}A&pB'\\ C&pD\end{pmatrix}\sigma .
 \tag{4}
\]
Modulo \(p\), \(A\sigma\) is the Frobenius on the nilpotent
\(H^1(\mathcal O)\) quotient.

For \(Y=X_n\) the group scheme \(G_n^D=\operatorname{Spec}k[G_n]\)
maps to \(J=\operatorname{Pic}^0 X\) by the associated line bundle for the
torsor \(Y\to X\). This is a monomorphism: a character giving a
base-trivial associated bundle is trivial, since the ratio of two
trivializations after pulling back to \(Y\) is an invertible function
from the base. Here proper geometric connectedness gives
\(H^0(Y,\mathcal O_Y)=k\), compatibly with base change.
A finite monomorphism is a closed immersion. These maps are compatible
under restriction, and the induced homomorphism on complete local
rings surjects onto \(R\): its reduction at \(n=1\) already surjects
on cotangent spaces. This is the asserted embedding of \(\T\).
When \(d=f\), the finite subgroups are the maximal multiplicative
subgroups of \(J[p^n]\), by their order.

The associated universal bundle, viewed as a \(k[G_n]\)-module sheaf,
is \(\pi_*\mathcal O_Y\) for \(\pi:Y\to X\) (inverting all deck
elements if the opposite action convention is used).
The equality \(B_Y=\pi^*B\) follows from the cartesian Frobenius square
for an \'etale morphism. Raynaud's divisor \cite[Thm.~4.1.1]{raynaud}
is locally the determinant of an equal-size two-term complex computing
cohomology of \(B\) tensored with the Poincar\'e bundle; one may obtain
such a complex by twisting by a sufficiently positive divisor and
using the restriction to that divisor. Projection formula then gives,
also on the nonreduced scheme \(G_n^D\),
\[
 (\theta_n)=\operatorname{Fitt}_{0,k[G_n]}H^1(Y,B_Y).
 \tag{5}
\]
The exact sequence defining \(B_Y\) computes this group as the cokernel
of Frobenius on \(H^1(Y,\mathcal O_Y)\), with only the target's scalar
action twisted by the absolute Frobenius. The bijective Frobenius part
has zero cokernel. The presentation on the nilpotent part therefore
has matrix \(\sigma^{-1}(\overline A)\): applying \(\sigma^{-1}\) to
coefficients identifies the twisted target with the untwisted one,
and the group symbols are unchanged. Thus
\((\theta)=(\sigma^{-1}\det\overline A)\) by (5) and completeness.
Simultaneous inversion of the group coordinates and the coefficient
automorphism preserve all directional orders.

The \(F\)-action commutes with character projectors after adjoining
\(\zeta_{p^n}\) and extending \(\sigma\) to fix it.
Slopes pair under Cartier duality between \(\chi\) and \(\chi^{-1}\);
these characters are cyclotomic conjugates, so in each summand
\(s_i+s_{2t+1-i}=1\).
The least slope of \(\bigwedge^tF\) is \(H\). It equals the limit of
\(m^{-1}\) times the smallest entry valuation in the \(m\)-fold iterate,
as follows from Dieudonn\'e--Manin and bounded losses on changing basis.
In its matrix from (4) only the first column can have entries
not divisible by \(p\); the first diagonal entry has valuation
\(w=v_p(\det A(\chi))\). In the path expansion of an iterate, each
stay at the first state costs \(w\), and a departure followed by a
return or by another step away costs at least \(1\) over the two steps.
At most one departure is unpaired. Hence the smallest valuation is
at least \((m-1)\min(w,1/2)\). If \(w<1/2\), the first diagonal entry
of the \(m\)-fold iterate has a unique cheapest path, of cost \(mw\).
It follows that \(\min(H,1/2)=\min(w,1/2)\).
Upon substituting \(Z=\zeta_{p^n}-1\), the first nonzero mod-\(p\)
term of order less than \(e_n\) is uniquely cheapest; if no such term
exists the value has valuation at least \(1\).
This proves (1). Changing the primitive lift does not affect the
series modulo \(Z^{p^n}\), hence does not affect the truncation.

\section{Finite character cells and exact counts}
\paragraph{Cyclic data.}
Put \(h=2t\). On each character summand there is a cyclic vector from
the finite set of vectors with Teichm\"uller coordinates from
\(\F_{p^h}\). To see this, the determinant of the symbolic columns
\(\sum_j x_j^{p^i}F^ie_j\), \(0\le i<h\), is nonzero:
column choices are encoded uniquely in the base-\(p\) exponent
digits, and some choices give independent columns since each
\(F^ie_j\) is a basis. Its degree in each variable is less than \(p^h\).
It cannot vanish on the indicated product set.
For each candidate \(v\) let \(D_i\) be the signed determinant obtained
by deleting column \(i\) from \(v,Fv,\ldots,F^hv\).
These are finitely many elements of \(\Lambda\).
For a candidate with \(D_h(\chi)\ne0\), the polygon is the lower hull
of \((h-i,v_pD_i(\chi))\), ignoring zero coefficients.
Indeed, after a finite ramified extension fixing the Frobenius action
on its chosen uniformizer, each slope block splits into scalar
semilinear summands. In the standard slope \(a/b\) block choose
\(c\) of valuation \(a/b\) and solve
\(\sigma^b y=(c^b/p^a)y\) for a unit \(y\) by successive lifting from
the algebraically closed residue field. The vectors
\(\sum_{i=0}^{b-1}c^{-i}\sigma^i(y[x])e_i\), for an \(\F_p\)-basis
\(x\) of \(\F_{p^b}\), give a basis by the Moore determinant.
Character projections preserve the split slopes (within each slope
they are matrices over the Frobenius-fixed field).
Projection onto one scalar summand right-divides the cyclic relation
in the skew-polynomial ring by its corresponding linear factor;
the image of that factor on the cyclic vector generates the kernel.
Induct on dimension. The minimum of coefficient valuation plus
index times a real weight is additive on skew-polynomial products:
off finitely many tied weights the cheapest products are unique,
and continuity covers the ties. This gives the stated lower hull.

\paragraph{Valuation cells.}
For finitely many elements of \(W[[\Z_p^d]]\), the finite-order
characters admit a finite disjoint partition, with a possibly different
integral basis in each cell. Put \(p^{m_i}\) for the coordinate orders
in decreasing order and \(z_i=m_i-m_{i+1}\), \(m_{d+1}=0\).
In each cell the \(z_i\) are fixed nonnegative integers or range
independently above fixed lower bounds, the number of characters per
order vector is \(C p^{\sum m_i}\) for a positive rational \(C\),
and each series is identically zero or has valuation
\(c_0+\sum c_i p^{-m_i}\) for rational \(c_i\).
For the proof, cover the compact primitive projective direction space
by congruence balls. Around each center take it as the first basis
direction and expand a series as \(\sum_{j\ge0}X^j f_j(Y)\).
Noetherianity means the coefficient ideal is generated by a finite
initial segment \(j\le M\) simultaneously for all series. Take a
direction ball \(D\) digits deep with \(p^D>M\).
There the first order is \(p^{m_1}\), and the remaining orders are
at most \(p^{m_1-D}\) once \(m_1>D\). Their values lie in the coarser
valuation group. Thus the nonzero terms for \(j\le M\) have distinct
valuations modulo the coarse group, since \(j/e_{m_1}\) are distinct
modulo it. Every higher term has valuation strictly larger than a
term among \(j\le M\), by coefficient ideal generation. The
valuation is therefore the minimum among these finitely many terms.
Repeat in the remaining coordinates; bounded terminal orders may
be fixed individually. At each stage a finite disjoint cover is
obtained by taking maximal balls in a finite cover, since intersecting
congruence balls are nested. Multiplying \(\varphi(p^{m_i})\) for
unfixed coordinate characters gives the cell's count.

The signs of the valuation comparisons and lower-hull comparisons
can be made constant by a finite refinement. Consider a sum of
rational multiples of \(p^{-m_i}\), including a constant term with
exponent zero. If the gap after the smallest remaining exponent is
large enough, its nonzero coefficient dominates the rest. Otherwise
fix the gap at one of finitely many values, merge the first two terms,
and repeat. If a canceled position must be skipped, a sum of adjacent
nonnegative gaps is tested against a fixed threshold by fixing its
small preceding terms until the threshold is crossed. This justifies
the refinement and also covers comparisons across two ordered lists
once their exponents are weakly ordered.

\paragraph{Multiplicity and distinct values.}
For a monomial \(p^{-\sum\beta_i m_i}\) from a polynomial in the slopes,
its contribution to the normalized sum at \(m_1=n\) has geometric
factors with exponents
\(d-j+\sum_{i\le j}\beta_i\) on \(z_j\), since the normalizing
character count is \((1-p^{-d})p^{dn}\).
The resulting \(n\)-generating function has at most \(d\) denominator
factors \(1-p^{-a}x\), with integers \(0\le a\le d-1+\deg Q\).
Partial fractions give (3).

For distinct polygons (or slopes), consider two valuation cells
and merge their exponent lists, including the common \(n\) and zero.
Split by all possible weak orders and use the comparison just proved.
Equality of each coordinate value is then a Boolean combination of
integer difference bounds. Keep only the lexicographically first
representation of each output, encoding the cell and, for slopes,
the position in that cell as part of the representation.
This only requires eliminating existential integer variables from
difference bounds: after disjunctive normal form all the lower bounds
on an eliminated variable must be at most all its upper bounds,
with no new congruence condition. Remaining bounds concern sums of
adjacent \(z_i\) compared with fixed integers. Fix each \(z_i\) below a
threshold larger than these constants, or require it to be above the
threshold. The truth value is constant on the resulting subcells.
A subcell with \(a>0\) free gaps and total \(n\) contributes eventually
\(\binom{n-C+a-1}{a-1}\); one with no free gaps eventually contributes
zero. This proves Theorem~\ref{thm:count}.

\section{Geometry of exceptional directions}
Let \(V=\operatorname{Hom}(\Gamma,\Z_p)\). For a proper nonzero finitely
generated ideal \(I\) of \(k[[\Gamma]]\), let \(L_I\) be the minimum of
the orders of its specialized generators. There exist finitely many
proper saturated submodules \(V_j\subset V\) with
\[
 \{L_I=\infty\}=\bigcup_j V_j,\qquad
 \max_j p^{\ell_j(a)}\le L_I(a)\le C\max_j p^{\ell_j(a)},
 \quad
 \ell_j(a)=\sup\{m:a\in V_j+p^mV\}.
 \tag{6}
\]
In a basis adapted to such a submodule, its formal subtorus is
defined by the transverse variables. If \(I\) vanishes there,
this directly gives the lower bound.
For the upper bound use induction in dimension; in dimension one
the order scales by \(p^{v_p(a)}\). In general orders satisfy
\(L_I(p^m a)=p^m L_I(a)\), so consider only primitive directions.
Choose the same finite congruence balls as above, now over \(k\).
On a ball \(a=(a_1,a')\) with \(a_1\) a unit and \(a'\) divisible by
\(p^D\), take \(I'\) generated by the coefficient series of the
generators expanded in the first variable. It is generated by initial
segments of degree at most \(M<p^D\). The specialized coefficient
orders are multiples of \(p^D\), so the minimum in the first
variable is unique within each generator, and
\(L_{I'}(a')\le L_I(a)\le L_{I'}(a')+M\).
If \(I'\) is the unit ideal the orders are bounded on this ball.
Otherwise append the first basis direction to each saturated
submodule given by induction for \(I'\). The original ideal vanishes
identically on each lifted subtorus and the transverse depths agree.
Take all these lifts and, if necessary, the zero submodule.
This proves (6). Any subtorus lying in the zero locus has its rational
cocharacter space contained in one of this finite list of spaces,
since a vector space over \(\mathbb Q_p\) cannot be covered by
finitely many proper linear subspaces. Saturation gives the
corresponding containment of lattices.

For \(I=(\theta)\), \(L\ge1\) since the nilpotent \(H^1(\mathcal O_X)\)
part implies \(H^0(X,B)\ne0\). If \(b=0\) the primitive orders are
bounded and depend only on finitely many digits. Equation (1) now
gives the eventual exact moments. Otherwise a positive-dimensional
submodule \(V_j\) of codimension \(r_j\) has
\[
 \Pr(\ell_j\ge m)=
 \frac{1-p^{-(d-r_j)}}{1-p^{-d}}p^{-r_jm}\qquad (m\ge1)
\]
on Haar-uniform primitive directions. The union estimate and a
maximal-dimensional submodule give \(\Pr(L\ge x)\asymp x^{-r}\).
Couple the characters by reducing these directions modulo \(p^n\).
On \(L<e_n/2\), (1) gives \(e_nH=L\), proving the total variation
estimate. More generally \(H\) is bounded above and below by
positive constants times \(\min(1,L/e_n)\).
Integrating \(q x^{q-1}\Pr(L>x)\) up to \(e_n\) yields all the
orders of magnitude in (2). Since \(H^q\) is a polynomial in the
ordered slopes, (3) turns these orders into exact asymptotic
equivalences with positive rational leading coefficients.
An exceptional primitive direction has \(H\ge1/2\) at every level.

Finally, if a formal subtorus \(\mathcal S\) is contained in the divisor,
take the scheme-theoretic closure \(A\) in \(J\) of its finite
subgroups \(\mathcal S[p^m]\). The restriction kernel on an affine
neighborhood of the identity is prime, since the formal torus ring
is a domain, and the subschemes are supported at the identity.
They are schematically dense also in the product of the resulting
closures: a finite independent family of functions remains independent
on a common sufficiently large finite subgroup, by the vanishing
intersection of the restriction kernels. Multiplication and inversion
therefore preserve the closure. Thus \(A\) is an abelian subvariety
contained in the divisor and \(f(A)\ge\dim\mathcal S\).
Conversely, when \(d=f\), the maximal multiplicative part of any such
subvariety is a formal subtorus of \(\T\) of dimension \(f(A)\).
This proves the geometric assertions and completes
Theorem~\ref{thm:mom}.

\section{Refinements from the exceptional subtori}
Retain the distinct inclusion-maximal submodules \(V_j\) of (6),
and suppose \(b>0\). For each of dimension \(b\) write
\(V=V_j\oplus\Z_p^r\), with adapted variables \(T,U\), and define
\[
 d_j(y)=\ord_W\theta\bigl(T,(1+W)^{y_1}-1,\ldots,
                      (1+W)^{y_r}-1\bigr)
 \quad (y\in(\Z_p^r)^\circ).
\]
The coefficients in this order computation are in \(k[[T]]\).
The function \(d_j\) has positive finite values: an infinite value
would give a larger subtorus in the divisor. Each finite-order
test is determined by finitely many digits of \(y\), so \(d_j\)
is bounded and locally constant by compactness. With probability Haar
measure on the primitive transverse vectors, set
\[
 \kappa=\frac{(1-p^{-b})(1-p^{-r})}{1-p^{-d}}.
\]
Then the critical coefficient in (2) is
\[
 C_r=\left(\frac p{p-1}\right)^r
          \kappa\sum_{\dim V_j=b}\int d_j(y)^r\,dy .
 \tag{7}
\]
In codimension one the integral is the divisor multiplicity along
the subtorus. If \(t=1\) and \(q>r\), the corresponding coefficient is
\[
 C_q=\kappa\sum_{\dim V_j=b}\sum_{v\in\Z}
      p^{-rv}\int
      \min\!\left(\frac12,\frac p{p-1}p^v d_j(y)\right)^q\,dy .
 \tag{8}
\]
Here and below \(\theta\ne0\) in these refinements.

To prove the formulae, assign each primitive \(a\) to a submodule
attaining \(m=\max_j\ell_j(a)\), counting ties in a fixed order.
For \(\dim V_j=b\) the unrestricted shell \(\ell_j=m\ge1\) consists
of \((x,p^m y)\) with \(x,y\) independently primitive and has
probability \(\kappa p^{-rm}\). For almost all \(x\), \((x,0)\) lies
in no other submodule on the list, so the assignment is eventually
uniquely to \(j\). Fix \(y\). The coefficient of \(W^{d_j(y)}\)
has finite directional order for almost all \(x\), by (6) applied in
the \(T\) variables (a nonzero constant causes no exception).
For such a pair there is a finite integer \(D(x,y)\) with
\[
 L(x,p^m y)=p^m d_j(y)+D(x,y)
\]
for all sufficiently large \(m\): once \(D(x,y)<p^m\), no later
term can have the same order. On assigned shells the quotient
\(p^{-m}L\) is uniformly bounded by (6). A lower-dimensional submodule
of positive dimension contributes \(O(p^{-m})\) or less to the
\(r\)-th moment of \(L\) on shell \(m\); a zero-dimensional submodule
has no positive-depth primitive shell. Dominated convergence now
gives the limiting critical moment per shell. For \(m\le n-C\)
with fixed large \(C\), the truncation in (1) does not apply.
The omitted shells contribute \(O(1)\) to \(\mathbb E(e_nH)^r\),
by the boundedness of \(H\) and the shell probabilities.
Ces\`aro averaging over \(m\) gives (7). Formula (3) further implies
that subtracting the leading critical term leaves \(O(p^{-rn})\).
For (8), use (1) without loss when \(t=1\), write \(m=n+v\), and
sum by dominated convergence using
\(p^{-rv}\min(1,p^{qv})\) as a summable majorant.
The integrals reduce to finite rational averages, and both ends of
the series reduce to geometric sums.

\paragraph{A geometric degree bound.}
With \(\theta\ne0\), the eventual polynomials counting distinct
polygons and distinct individual slopes have degree at most \(b\).
If \(b>0\), the number of polygons is at least \(n-O(1)\).
In particular, if \(b=1\) its eventual polynomial is linear with
positive leading coefficient.
To prove the upper bound, fix one valuation cell with ordered
\(m_i\). If \(m_{b+1}\) is sufficiently large, the first \(b+1\)
coordinate characters are unconstrained except for their independent
fixed orders. For every \(V_j\) choose an integral linear form
vanishing on \(V_j\) with a nonzero coefficient among these first
coordinates. Conditional on the other coordinates, the contribution
of that one coordinate is uniform among roots of exact order
at least \(p^{m_{b+1}-c_j}\), for some fixed \(c_j\).
The probability that the linear-form character has order
less than \(p^{m_{b+1}-A}\) is therefore \(O_j(p^{-A})\).
Choose \(A\) so the sum of these probabilities is less than one.
A representative exists for which
\(\ell_j(a)\le n-m_{b+1}+A\) for all \(j\).
Indeed, membership in \(V_j+p^\ell V\) makes the linear-form order
at most \(p^{\max(n-\ell,0)}\).
By (1) and (6), this gives \(H=O(p^{-m_{b+1}})\) when
\(m_{b+1}\) is large; the whole cell has that same height.

If every gap \(z_i\) for \(i\ge b+1\) is fixed, all the lower orders
\(m_{b+1},\ldots,m_d\) are fixed. Otherwise let \(j_0\) be the first
free gap among those indices. Varying only \(z_{j_0}\) to infinity
forces the slopes to approach \((0^t,1^t)\), by the height bound
and the slope pairing. In the slope's expression
\(c_0+\sum_i c_i p^{-m_i}\), the sum for \(i>j_0\) plus the constant
must therefore be the corresponding limiting slope, for every
permitted choice of the other gaps. Also \(m_{b+1},\ldots,m_{j_0}\)
differ by fixed offsets. For fixed \(m_1=n\) the value thus depends
on at most \(m_2,\ldots,m_{b+1}\), giving \(O(n^b)\) outputs.
In the case \(b=0\) this says there is a bounded number of outputs.
For the lower bound choose one maximal-dimensional \(V_j\) and
primitive \(x,y\) as in the previous proof with \(D(x,y)<\infty\).
As \(m\) runs from a fixed point to \(n-C\), the distinct values
\(p^m d_j(y)+D(x,y)<e_n/2\) give distinct central heights by (1).

\section{The genus-three case in characteristic two}
\begin{theorem}[Biel\-liptic directions]\label{thm:genus3}
Suppose \(p=2\), \(g=3\), \(f=d=2\), and let \(u\) count the distinct
elliptic subgroups of \(J\) arising as pullbacks along separable
degree-two maps to ordinary elliptic curves.
Then \(\theta\ne0\) and \(0\le u\le3\).
Writing \(s=H\), the slopes are \(s,1-s\).
If \(u=0\), then \(s=O(2^{-n})\) uniformly and the distribution of
\(2^{n-1}s\) is eventually a fixed finite distribution.
If \(u>0\), the \(u\) exceptional projective directions have
\(s=1/2\) at every level, whereas each other fixed direction has
\(s\to0\). There are exactly \(n+c\) distinct polygons for all large
\(n\), and for some \(C_X\in\mathbb Q\),
\[
 2^{n-1}\mathbb E s
 =\frac{u}{3}n+C_X-\frac{u}{3}\,2^{4-n}
 \tag{9}
\]
eventually. Ordinary elliptic curves admit separable Artin--Schreier
double covers realizing \(u>0\).
\end{theorem}

\begin{proof}
In characteristic two \(B\) is a degree-two line bundle with
\(B^2=\omega_X\); for a separating variable \(z\),
\(B=\mathcal O_X(\operatorname{div}(dz)/2)\).
Locally \(z=a^2+v b^2\) for a parameter \(v\), so the section has
coefficient \(b\) and \(dz=b^2dv\); this also shows that squares of
sections of \(B\) give Cartier-zero differentials.
Here \(h^0(B)=1\) by the Frobenius sequence and the one-dimensional
nilpotent part of \(H^1(\mathcal O_X)\).
The support of \(\Theta_B\) is a translate of \(W_2\), hence an
irreducible surface. It contains a translate of the Abel curve
through zero, so generates \(J\). Consequently it contains no
abelian surface; by the closure argument above, \(\theta\ne0\).
The exceptional directions are exactly the formal completions
of the ordinary elliptic subgroups lying in \(\Theta_B\).

\paragraph{Classifying the elliptic subgroups.}
Let \(E\hookrightarrow J\) be such an ordinary elliptic subgroup and
let \(\pi:X\to E\) be the morphism furnished by duality via the
principal polarizations and the Abel map, with pullback the given
embedding (up to sign). Write \(D=\deg\pi\).
It is separable: otherwise it factors through the Frobenius isogeny
of its target with a twist, whose dual has nontrivial group-scheme
kernel. For the same reason it does not factor through a nontrivial
connected finite \'etale isogeny. Thus
\(\pi_1(X)\to\pi_1(E)\) is onto: a proper closed image would miss a
finite abelian quotient and yield precisely such a factorization.

The bundle \(V=\pi_*B\) has degree zero, rank \(D\) and is self-dual
by finite-map duality. It has a section after tensoring by every
degree-zero line bundle on \(E\). It cannot be semistable, since
in that case such a section produces the corresponding inverse
line bundle among the finitely many Jordan--H\"older factors.
Choose a stable positive maximal-slope subbundle \(W_0\) of rank
\(a\) and degree \(l>0\); self-duality gives \(2a\le D\).
For an ordinary elliptic curve there is a cyclic connected \'etale
isogeny \(e:E'\to E\) of degree \(a\). Its pullback of \(W_0\) is
semistable of integral slope \(l\): any maximal destabilizing bundle
would descend. After twisting to slope zero, a semistable rank-\(a\)
bundle \(U\) has a degree-zero line subbundle. Indeed \(U(P)\) has at
least \(a\) independent sections; the determinant of \(a\) of them
vanishes at some point (or identically), giving a nonzero linear
combination vanishing at that point. Twist back and saturate, using
semistability to preserve degree zero. Thus there is a line subbundle
\(L\) of degree \(l\) in \(e^*W_0\).
Adjunction gives a nonzero map \(e_*L\to W_0\), an isomorphism by
semistability of \(e_*L\) and stability of \(W_0\) at equal rank and
slope. Semistability follows after pulling back, when \(e_*L\) becomes
the sum of its translates.

Now \(X'=X\times_E E'\) is connected and
\(\pi'_*\pi_1(X')=\pi_1(E')\) by the surjectivity above. Pull the
nonzero map \(\pi^*W_0\to B\) to \(X'\). Some and therefore all
translated summands \(\pi'^*g^*L\) map nontrivially to the pulled
back \(B\). Comparing degrees yields \(Dl\le2a\), so \(l=1\),
\(D=2a\), and all these maps are isomorphisms.
The pullback on degree-zero line bundles of \(E'\) is injective on
\(k\)-points. The norm kills the kernel by \(D\); a prime-to-two
torsion class in it would give an \'etale isogeny lift, and a
class of order two represented by \(2D_0=\operatorname{div}(h)\)
would make \(h\) a square in the separable function-field extension
and hence already downstairs. Thus \(g^*L\simeq L\) for every deck
translation. A degree-one line bundle has no nonidentity translation
stabilizer, proving \(a=1\) and \(D=2\).

Conversely, a separable double cover of an ordinary \(E\) has exactly
one branch point by Deuring--Shafarevich, and different \(4P\) by
Riemann--Hurwitz. Put \(Q=\pi(P)\); pulling back differentials shows
\(B=\pi^*C\), \(C=B_E(Q)\), \(\deg C=1\).
The quotient \(\pi_*\mathcal O_X/\mathcal O_E\) is a line bundle
of degree \(-2\), so the map on \(H^1(\mathcal O)\) is injective.
The order-two square argument also gives injectivity on \(k\)-points
of the pullback kernel (the norm kills it by two); thus pullback is
a closed immersion on Jacobians. The projection formula with the
same quotient line bundle gives
\(h^0(X,B\otimes\pi^*M)=1\) for every \(M\in\operatorname{Pic}^0E\).
Therefore its elliptic image lies in the theta divisor.

\paragraph{Transverse coefficient.}
Choose coordinates \((T,U)\) on \(\T\) with this elliptic formal
direction given by \(U=0\). We claim
\[
 \theta(T,U)=U\bigl(T^2 v(T)+U w(T,U)\bigr),\qquad v(0)\ne0.
 \tag{10}
\]
Along \(E=\operatorname{Pic}^0 E\) the theta conormal is spanned by
\(s_+(M)s_-(M)\in H^0(X,\omega_X)\), where \(s_\pm\) are the unique
sections up to scale of \(B\otimes\pi^*M^{\pm1}\).
The determinant presentation of the divisor has corank one there;
its first-order variation pairs the deformation obstruction
\(u_{ij}s_+\) with \(s_-\) by Serre duality. The product is nonzero,
so the divisor is smooth at all these points.
Via the linear embedding of \(\mathbb P H^0(E,C^2)\), this conormal
line gives the map sending \(M\) to the divisor \(q_+(M)+q_-(M)\)
in \(|C^2|\), where \(q_\pm(M)\) correspond to \(C\otimes M^{\pm1}\).
It is the degree-two pencil of \(C^2\): the first point is an
isomorphism from \(E\) to the curve and the second its complementary
point in the pencil. The fiber over \(2q_+(0)\) is supported at the
origin and has scheme length two.

The tangent plane of \(\T\) is the Frobenius image on
\(H^1(\mathcal O_X)\). Indeed Verschiebung is an isomorphism on the
maximal multiplicative part, its differential is the relative
Frobenius pullback on \(H^1(\mathcal O_X)\), and both tangent
dimensions equal two. At the origin the conormal differential
is a square from \(B\), which is Cartier zero and thus annihilates
this tangent plane. Along \(E\) the conormal always annihilates
the invariant tangent line of \(E\). Evaluate it on a second
invariant vector spanning the plane. This defines a nonzero
linear form on the conormal pencil, since otherwise the entire
pencil would annihilate a fixed plane and hence be constant in
the three-dimensional cotangent space. Its zero corresponds to
the origin's image and is simple on the pencil. Pulling back shows
that its vanishing order on \(E\) at the origin is exactly two.
On \(U=0\) the invariant transverse vector differs from
\(\partial/\partial U\) by a unit and a tangent vector, so
\(\partial_U\theta(T,0)\) has order exactly two.
Together with \(\theta(T,0)=0\) this proves (10).
The other exceptional directions have distinct prime equations in
\(k[[T,U]]\). Restricting their product to \(U=0\), each contributes
at least one to this transverse order. Thus \(u-1\le2\).

\paragraph{Exact counts.}
Fix disjoint congruence neighborhoods \(v_2(a_2)\ge K\), \(K\ge2\),
of the exceptional directions in their respective adapted bases;
\(a_1\) is then a unit. By (10), for \(j=v_2(a_2)\ge K\) finite,
\(L=2^j+2\). Such a shell has primitive probability \(2^{-j}/3\).
Outside the neighborhoods the finitely many possible \(L\) values
are determined by a fixed finite set of digits. Since
\(e_n=2^{n-1}\) and \(s=\min(1/2,L/e_n)\), each neighborhood
contributes to \(e_n\mathbb E s\), for large \(n\),
\[
 \frac13\left(\sum_{j=K}^{n-3}(1+2^{1-j})
                    +2^{n-2}\sum_{j\ge n-2}2^{-j}\right)
 =\frac13\left(n-K+2^{2-K}-2^{4-n}\right).
\]
The contribution from outside the neighborhoods is eventually a
rational constant. Each neighborhood supplies the same list
\(2^j+2\) for \(K\le j\le n-3\), and the truncated height
\(2^{n-2}\), after scaling by \(e_n\). Coincidences with the bounded
outside list stabilize. This proves (9) and the formula \(n+c\).
For \(u=0\), use the bounded-order case of
Theorem~\ref{thm:mom}.

For examples, on any ordinary elliptic curve choose a rational
function with sole pole \(3Q\), by Riemann--Roch. For
\(y^2-y=w\) the odd-order pole makes the cover connected and totally
ramified there, unramified elsewhere. If \(v\) is a uniformizer
at \(Q\), \(v^2y\) is a uniformizer upstairs and its difference
under the nontrivial automorphism has valuation four.
The different is four, so the smooth model has genus three and
\(p\)-rank two by Riemann--Hurwitz and Deuring--Shafarevich.
Its maximal unramified abelian pro-two tower has rank two, and
the double-cover pullback supplies \(u>0\).
\end{proof}

\section*{Relation to earlier work}
Cais's control theorem is an input, and the cyclic-vector approach
has precedent in the one-variable results of Cais--Lewis \cite{caislewis}.
The finite character-cell argument is related to Monsky's finite
partitions \cite{monsky}. The additional conclusions here concern the
theta reading of the truncated central height, the dimension threshold
for moments, and the count of \emph{distinct} polygons in multiple
variables. In the genus-three application it is the local theta contact order and the resulting exact mean-height identity, not the existence of ordinary elliptic quotients itself, that is at issue.

\noindent AI tools used: ChatGPT
\end{document}